\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\T}{\mathcal T}
\newcommand{\R}{\mathcal R}
\newcommand{\ord}{v_p}

\title[Successive differences of binomial sums]{A congruence of order five in the height for successive differences of binomial sums}
\hypersetup{pdftitle={A congruence of order five in the height for successive differences of binomial sums},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\date{December 29, 2026}
\begin{document}
\begin{abstract}
We consider the sum of the squares of the binomial coefficients in row $N$, weighted at index $k$ by the $s$th power of the binomial coefficient with upper index $N+k$ and lower index $k$. For every nonnegative integer $s$ and every prime $p\ge5$, the difference from height $b-1$ to height $b$, divided by $p^{3b}$, changes at the next step by a multiple of $p^{2b}$, with the possible loss of one power at five. This holds for every positive multiplier and includes both classical Ap\'ery sequences. The proof organizes the changes by the first height of each index. Reflection reduces the possible error to two coefficients, which we determine by two Vandermonde identities.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For integers $N,s\ge0$ define
\[
 T_s(N,k)=\binom Nk^2\binom{N+k}k^s,\qquad
 A_s(N)=\sum_{k=0}^N T_s(N,k).
\]
The choices $s=1$ and $s=2$ give the Ap\'ery sequences for $\zeta(2)$ and $\zeta(3)$. We also use $s=-1$ as an auxiliary rational identity. Fix a prime $p\ge5$ and put $\delta=1$ for $p=5$ and $\delta=0$ otherwise. We normalize the valuation on $\Qp$ by $\ord(p)=1$ and $\ord(0)=+\infty$. Its ring of integers is denoted by $\Zp$. A congruence modulo $p^a$ means that the difference belongs to $p^a\Zp$.

For integers $n,b\ge1$ put
\[
 E_b(n,s)=\frac{A_s(np^b)-A_s(np^{b-1})}{p^{3b}},\qquad
 \Delta_b(n,s)=E_{b+1}(n,s)-E_b(n,s),\quad e_b=2b-\delta .
\]
The integrality of $E_b$ for $s\ge0$ follows from the binomial family of Osburn, Sahu and Straub \cite{OSS}. Liu \cite{Liu} evaluates the next digit for that family. The broader convergence theorem in \cite[Theorem 3.1]{PM} uses normalization by $p^{3b-2}$ and gives height $6h+8$ for precision $h\ge2$, uniformly in three exponents. The sharper error estimate in \cite[Theorem 7.2]{PM} assumes that the first exponent is at least four. For the squared coefficient this estimate cannot be invoked. Indeed at $N=p^b$, $k=1$, the factor $\binom Nk^2$ contributes only $2b$ powers of $p$, and $(N+1)^s$ is a unit. Here we sum these contributions before estimating them. We take the first exponent equal to two and omit the third binomial factor.

\begin{introtheorem}\label{A}
For every $s\ge0$, $n\ge1$, $b\ge1$ and prime $p\ge5$ one has
\begin{equation}\label{goal}
 A_s(np^{b+1})-(1+p^3)A_s(np^b)+p^3A_s(np^{b-1})
 \equiv 0\pmod {p^{5b+3-\delta}} .
\end{equation}
Equivalently $\Delta_b(n,s)\in p^{e_b}\Zp$.
\hfill\textup{\hyperref[end]{Proof in \S\ref*{end}.}}
\end{introtheorem}
Indeed multiplication by $p^{3(b+1)}$ clears both denominators and $3(b+1)+e_b=5b+3-\delta$. Both $s=1$ and $s=2$ occur with the same precision, even when $p\mid n$.

\begin{introcorollary}\label{B}
For $s\ge0$ there is a limit $E_\infty(n,s)\in\Zp$. With $v=\ord(n)$,
\[
 E_\infty(n,s)-E_b(n,s)\in p^{2b+5v-\delta}\Zp .
\]
In particular $h$ digits for any $h\ge1$ are obtained at height $\lceil(h+\delta)/2\rceil$.
\end{introcorollary}
\begin{proof}
Write $n=p^v m$. Substitution gives $E_j(n,s)=p^{3v}E_{j+v}(m,s)$. By Theorem~\ref{A} each increment at $j\ge b$ has valuation at least $3v+2(j+v)-\delta$. The increments tend to zero. Completeness and the ultrametric inequality applied to the telescoping sum give the assertion, using the integrality above.
\end{proof}

\section{Proof strategy and dependencies}
Each nonzero index is obtained by multiplying an index prime to $p$ by successive powers of $p$, or by starting in the original row. The logarithm of a factorial quotient controls each multiplication. For the indices starting later, we remove the last base-$p$ digit by summing a complete block. The resulting function of a row variable $M$ has a simple pole at most. We estimate its coefficients of $M^{-1},1,M$ separately. At the last two coefficients the only possible errors have respective factors $s-2$ and $(s-2)^2$. The specializations $s=0,-1$ determine both errors at every step.

\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small,
 n/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=38mm},
 e/.style={n,dashed,draw=citeblue},m/.style={n,thick,fill=black!5}]
\node[n] (d) at (-4.7,0) {Factorial dilation\\Lemma~\ref{dilation}};
\node[n] (t) at (0,0) {Reflected sums\\Lemma~\ref{powers}};
\node[n] (v) at (4.7,0) {Two specializations\\Lemma~\ref{anchors}};
\node[n] (r) at (-4.7,-1.7) {Block recurrence\\Lemma~\ref{rec}};
\node[n] (l) at (0,-1.7) {Coefficient estimates\\Lemma~\ref{auxcoeff}};
\node[n] (i) at (0,-3.5) {Induction\\Proposition~\ref{ind}};
\node[e] (o) at (4.7,-3.5) {Integrality\\\cite{OSS}};
\node[m] (a) at (-4.7,-5.2) {Theorem~\ref{A}\\Section~\ref{end}};
\node[m] (b) at (4.7,-5.2) {Corollary~\ref{B}\\Section 1};
\draw[->] (d.north) -- ++(0,0.45) -| (v.north);
\foreach \x/\y in {d/r,t/l,r/i,l/i,v/i,i/a,r/a,o/b,a/b}{\draw[->] (\x)--(\y);}
\end{tikzpicture}
\end{center}
Solid thin boxes give steps proved here. The dashed box gives the external input for integrality, and the heavy boxes give the principal conclusions.

\section{Factorial quotients and the two specializations}
Write $\R(X_1,\ldots,X_d)=\Zp\langle X_1,\ldots,X_d\rangle$ for power series with integral coefficients tending to zero as total degree tends to infinity. These restricted series converge on integral arguments. Bounds on a series are coefficientwise. For $j\ge1$ put
\[
 H_j^*=\sum_{u=1}^{p-1}u^{-j},\quad
 S_j(X)=\sum_{r=0}^{X-1}r^j\quad(X\ge0),\qquad
 g(X)=\sum_{j\ge1}\frac{(-1)^{j-1}p^j H_j^*}{j}S_j(X).
\]
We use the polynomial extension of $S_j$. Indeed $r^j$ is an integral combination of $a!\binom ra$ for $0\le a\le j$, by the recursion for multiplication by $r$. Summing replaces $\binom ra$ by $\binom X{a+1}$. The denominators therefore divide $(j+1)!$.

\begin{lemma}\label{gamma}
One has $g(X)=\sum_{i\ {\rm odd}}\gamma_i X^i$ in $\R(X)$, with
\[
 \ord(\gamma_3)\ge3,\qquad \ord(5\gamma_5)\ge5-\delta,\qquad
 \ord(\gamma_i)\ge5\quad(i\ge7).
\]
For $a\ge0$ an integer,
\[
 \frac{(pa)!}{p^a a!((p-1)!)^a}=\exp g(a).
\]
\end{lemma}
\begin{proof}
We use $\log(1+z)=\sum_{j\ge1}(-1)^{j-1}z^j/j$ and $\exp z=\sum_{j\ge0}z^j/j!$ for $z\in p\Zp$. The bounds $\ord(j)\le\log_p j$ and $\ord(j!)=\sum_{i\ge1}\lfloor j/p^i\rfloor\le j/(p-1)$ give convergence, so the formal inverse and product identities hold there. The factorial quotient is the product of $1+pr/u$ for $0\le r<a$, $1\le u<p$. Taking the $p$-adic logarithm gives the series. The coefficient valuations in its $j$th summand are at least
\[
 j-\ord(j)-\ord((j+1)!)+\ord(H_j^*).
\]
This tends to infinity by the factorial valuation formula. The product of $1+pX/u$ over $u$ is unchanged under $X\mapsto-1-X$ by $u\mapsto p-u$. Thus $g(X+1)-g(X)$ has that symmetry. Summing at negative integers gives $g(-a)=-g(a)$. A nonzero restricted series cannot have zeros tending to zero, since near zero its lowest nonzero term dominates. This proves oddness.

For clarity, $H_j^*\equiv0\bmod p$ if $p-1\nmid j$, by rescaling the units. For $j=2$ this gives the third power of $p$ and $j=3$ already has three. For $j=4$ the bound is at least five except at five, where it is three. For $j=5$ it is at least five except at five, where it is at least three. The term $j=1$ has degree two. For $6\le j\le9$ substitution gives at least five, including $j=7$ at seven and $j=9$ at five. For $j\ge10$ use $\ord((j+1)!)\le(j+1)/4$ and $\ord(j)\le\log_5 j$. This proves the bounds.
\end{proof}

For $a\ge0$ and $i\ge3$ odd set $D_i(a,k)=a^i-k^i-(a-k)^i$ and
\[
 P_i(Y,k)=2D_i(Y,k)+sD_i(Y+k,k),\quad
 z_a=p^{3a+3},
\]
\[
 L_a(Y,k)=\sum_{\substack{i\ge3\\i\ {\rm odd}}}\frac{\gamma_i}{p^3}p^{(i-3)a}P_i(Y,k)
.
\]
Put $B_a=(\exp(z_a L_a)-1)/z_a$ and $R_a=\prod_{j=0}^{a-1}\exp(z_jL_j)$, the empty product being one.
\begin{lemma}\label{dilation}
For integers $0\le k\le Y$,
\[
 T_s(p^aY,p^ak)=T_s(Y,k)R_a(Y,k).
\]
Moreover $L_a,B_a\in Y\R(Y,k)$ and
\[
 L_{a+1}-L_a,\quad R_{a+1}B_{a+1}-R_a B_a
 \ \in\ p^{2a+2-\delta}Y\R(Y,k).
\]
These assertions include $s=-1$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{gamma} to each factorial. The powers of $p$ and $(p-1)!$ cancel. In the logarithm of one dilation the linear coefficient cancels, leaving exactly $z_a L_a$. Each $P_i$ vanishes at $Y=0$ and $P_5/5$ has integral coefficients by the binomial theorem. The bounds of Lemma~\ref{gamma} give the integrality after division by $Y$. In the difference the cubic disappears, the fifth term has the factor $p^{2a+2-\delta}$ and all later ones have at least $p^{4a+2}$. Finally
\[
 B_a-L_a\in z_a Y^2\R(Y,k),\qquad R_{a+1}-R_a\in z_aY\R(Y,k).
\]
Indeed in the first statement the exponential term of index $j\ge2$ has factor $z_a^{j-1}/j!$ divisible by $z_a$, since $\ord(j!)\le (j-1)/4$ and $2$ is a unit. The second statement follows by taking the last factor. As $3a+3\ge2a+2-\delta$, the claims follow.
\end{proof}

\begin{lemma}\label{anchors}
One has $\Delta_b(1,0),\Delta_b(1,-1)\in p^{e_b}\Zp$.
\end{lemma}
\begin{proof}
The coefficient of $X^N$ in $(1+X)^N(1+X)^N$ gives $A_0(N)=\binom{2N}N$. Likewise
\[
 A_{-1}(N)=\sum_k\frac{\binom Nk\binom{2N}{N-k}}{\binom{2N}N}
 =\frac{\binom{3N}N}{\binom{2N}N}.
\]
The summand identity follows by cancelling factorials. Both products are units initially at $N=1$. In the proof of Lemma~\ref{dilation} replace $P_i$ by $D_i(2,1)$ or $D_i(3,1)-D_i(2,1)$, respectively. The same estimates apply without the variable $Y$, since each $D_5$ is divisible by five. For either product the difference of normalized changes equals its initial value times $R_bB_b-R_{b-1}B_{b-1}$. The bound with $a=b-1$ proves the result.
\end{proof}

\section{Removing one digit at a time}
For $0\le k<N$ let
\[
 W(N,k)=\binom{N-1}k^2\binom{N+k}k^s,\qquad
 D(Y,k)=\prod_{\substack{1\le j\le k\\p\nmid j}}(1-Y/j)^2(1+Y/j)^s .
\]
The letter $D$ without a subscript denotes this product only. Series in $Y$ below are first formal, evaluated at multiples of $p$ when geometric series occur. With $0\le u<p$, separating factors at multiples of $p$ gives
\begin{align}
 W(pM,px+u)&=W(M,x)D(pM,px+u)\quad(0\le x<M),\label{weight}\\
 T_s(N,k)&=\frac{N^2}{(k-N)^2}W(N,k)\qquad(k<N).\label{convert}
\end{align}
Indeed the first binomial of $W$ is squared, so the signs in its product disappear. The second identity follows from $\binom{N-1}k=(N-k)\binom Nk/N$.

For a Laurent series $V$ we write $[M^j]V$ for the coefficient of $M^j$. For a function of $k$ put $(\T f)(x)=\sum_{u=0}^{p-1} f(px+u)$. A subscript $*$ on $\T$ omits $u=0$. In each such sum the input variable is $k$, the output variable is $x$, and $M$ is held fixed. Define
\[
 U(M,x)=\frac1{pM}\T_*\left(\frac{D(pM,k)}{(k-pM)^2}\right)(x).
\]
For a unit $k$ put
\[
 J_a(Y,k)=\frac{R_a(Y,k)B_a(Y,k)}{Y(k-Y)^2},
\quad G_0=J_0,\quad G_b=J_b-J_{b-1}\quad(b\ge1).
\]
Extend these functions by zero at nonunits. Lemma~\ref{dilation} permits division by $Y$ and places all coefficients in $Y$ of $G_b$ in $p^{e_b}\Zp$ for $b\ge1$. Put $e_0=0$ for the corresponding bound on $G_0$. Define
\begin{align}
 F_0(M,x)&=U(M,x),\nonumber\\
 F_{b+1}(M,x)&=\T\big(D(pM,k)(F_b(pM,k)+G_b(pM,k))\big)(x)
            -\mathbf1_{b=0} U(M,x)\quad(b\ge0).\label{transfer}
\end{align}
The indicator in \eqref{transfer} is one for $b=0$ and zero otherwise.

\begin{lemma}\label{rec}
For $s\ge0$, and also for $(n,s)=(1,-1)$, one has for $b\ge1$
\begin{equation}\label{master}
 \Delta_b(n,s)=
 \sum_{k=0}^{n}T_s(n,k)(R_bB_b-R_{b-1}B_{b-1})(n,k)
 + n^3\sum_{x=0}^{n-1} W(n,x) F_b(n,x).
\end{equation}
\end{lemma}
\begin{proof}
Write $N_h=np^h$. Every index $0\le k\le N_j$ at height $j$ belongs to exactly one group
\[
 k=p^j l,\quad 0\le l\le n,\qquad\text{or}\qquad
 k=p^{j-h}l,\quad 1\le h\le j,\quad 0<l<N_h,\quad p\nmid l .
\]
The first group in $E_j$ gives $\sum_l T_s(n,l)(R_{j-1}B_{j-1})(n,l)$ by dilation. For the second group with $h<j$ put $a=j-h-1$. Its individual term in $E_j$ is
\[
 p^{-3h}T_s(N_h,l) (R_a B_a)(N_h,l)
 = n^3 W(N_h,l)J_a(N_h,l).
\]
Here $p^{3a+3}$ from the dilation cancels all but $p^{3h}$ of the denominator, and \eqref{convert} gives the equality. For $h=j$ only the new row occurs. Equations \eqref{weight} and \eqref{convert} give its sum as
\[
 n^3\sum_{x=0}^{N_{j-1}-1} W(N_{j-1},x) U(N_{j-1},x).
\]
Subtract the expressions for $j=b+1$ and $j=b$. At $h=b$ we have $U(N_b,l)$ and $J_0(N_b,l)$, followed by the subtraction of $U(N_{b-1},x)$ one level lower. Grouping $l=px+u$ by \eqref{weight} gives exactly $F_1$ at that level. At $h=b-1,\ldots,1$ the additional aligned term is $J_{b-h}-J_{b-h-1}=G_{b-h}$. A further use of \eqref{weight} at each level gives \eqref{transfer} down to $F_b$. The first group gives the other sum in \eqref{master}.
\end{proof}

\section{Reflection and precision in a complete block}
We use the word trace for a sum over a block, such as $\T f$. We call a function of $x$ even or odd if its value at $-1-x$ is respectively its value or its negative at $x$. On the units we also use reflection at zero, $k\mapsto-k$, specifying the center. Put
\[
 K_{j,h}(x)=\sum_{\substack{0<u<p^h\\p\nmid u}}(p^h x+u)^{-j},\qquad
 P_h^{*}(x)=p^{-h}K_{2,h}(x)\quad(h,j\ge1).
\]
Thus $\T K_{j,h}=K_{j,h+1}$. Replacing $u$ by $p^h-u$ gives parity $(-1)^j$ about $-1/2$.

\begin{lemma}\label{powers}
For $h\ge1$, $P_h^{*}$ is integral restricted and
\[
 P_{h+1}^{*}-P_h^{*},\ K_{3,h},\ p^hK_{4,h}\in p^{2h-\delta}\R(x).
\]
In addition $P_1^{*}\bmod p$ is constant.
\end{lemma}
\begin{proof}
Set $Q=p^h$ and $C_j=K_{j,h}(0)$. Multiplication of the units modulo $Q$ by a generator modulo $p$ gives $C_2\in Q\Zp$ and, if $p>5$, $C_4\in Q\Zp$. At five the fourth-power sum has valuation at least $h-1$. Lifting each unit through its five translates multiplies the sum by five modulo the next power, since the linear changes sum to a multiple of that power. The initial lower bound is zero, so induction from $h=1$ suffices. Reflection gives $2C_3\equiv-3QC_4\pmod{Q^2}$ by expanding $(Q-u)^{-3}$. Hence $C_3$ has order at least $2h-\delta$. Expanding each denominator in powers of $Qx$ proves the claims for $K_{3,h}$ and $K_{4,h}$, and gives
\[
 P_h^{*}=C_2/Q-2xC_3+3Qx^2C_4+Q^2\R(x).
\]
It remains to compare the constants. Form $C_2$ at length $pQ$ by translating the units at length $Q$ by $wQ$, $0\le w<p$. After division by $pQ$ and subtraction of $C_2/Q$, the terms of degrees one and two are $-(p-1)C_3$ and $3Q C_4(\sum_w w^2)/p$. They have the desired order because $p\mid\sum_w w^2$. In degree three use $p\mid\sum_w w^3$, and in degrees $j\ge4$ use $Q^{j-1}/p\in Q^2\Zp$.
\end{proof}

For $j=1,2$ put $H_j(k)=\sum_{1\le t\le k,\ p\nmid t}t^{-j}$ for $k\ge0$. These functions have continuous extensions to $\Zp$. Indeed for $0\le u<p$ expansion gives
\begin{equation}\label{localseries}
 H_j(px+u)= H_j^* x+
 \sum_{a\ge1}\binom{-j}a p^a H_{j+a}^* S_a(x)
 +\sum_{t=1}^u(px+t)^{-j}.
\end{equation}
The series is restricted by the denominator estimate for $S_a$. The difference equation $H_j(k)-H_j(k-1)=k^{-j}$ at units and zero at nonunits holds by continuity. Summing it backwards gives
\[
 H_j(-1-k)=(-1)^{j+1}H_j(k).
\]
In particular $H_1$ is even and $H_2$ is odd. On units put $\bar H_j(k)=H_j(k)-1/(2k^j)$. These have respective parities $+,-$ under $k\mapsto-k$ by the difference equation.

Call a function of type I if for each $u$ its expansion at $k=px+u$ is a constant plus $p\R(x)$, and of type II if it is a constant plus $p$ times an integral linear term plus $p^2\R(x)$. Both classes are closed under sums and products. A restricted integral series in $k$, or in $k,k^{-1}$ on units and extended by zero elsewhere, is of type II by expansion. So are $H_1,H_2$ by \eqref{localseries}. Indeed $H_j^*$ is divisible by $p$, the coefficient $pH_{j+1}^*$ is divisible by $p^2$ for $j=1,2$, and $a-\ord((a+1)!)\ge2$ for $a\ge2$.

Consequently $\T f$ is constant modulo $p$ for type I and affine modulo $p^2$ for type II, coefficientwise. If $f$ is even of type II then $\T f$ is even and constant modulo $p^2$: an affine polynomial invariant under $x\mapsto-1-x$ has zero slope since $2$ is invertible. If $f$ is odd of type I then $\T f$ vanishes modulo $p$. These two conclusions also hold for $\T_*$ with the corresponding parity at zero on units, by pairing $u$ with $p-u$.

\section{The terms that can affect the precision}
Write $d=s-2$, $c=(s+2)/2$ and $q_s=c^2/2-d/4$. For the product in \eqref{weight},
\begin{equation}\label{Dtwo}
 D(Y,k)=1+YdH_1(k)+Y^2\big(d^2 H_1(k)^2/2-c H_2(k)\big)+O(Y^3).
\end{equation}
Here $O(Y^a)$ denotes terms of degree at least $a$ with integral coefficients. Expand the logarithms through degree two and add half the square of the linear term when exponentiating. For the product divided by $(k-Y)^2$, on a unit, the linear and quadratic coefficients of its logarithm after removal of $k^{-2}$ are
\[
 d\bar H_1(k)+c/k,\qquad -c\bar H_2(k)-d/(4k^2).
\]
This follows by adding $2Y/k+Y^2/k^2$ to the logarithm in \eqref{Dtwo}. Hence the first three coefficients of $U$, at degrees $-1,0,1$ in $M$, are
\begin{align}
 [M^{-1}]U&=P_1^{*},\nonumber\\
 [M^0]U&=d\T_*(k^{-2}\bar H_1)+c K_{3,1},\label{Ucoeff}\\
 [M]U&=p\T_*\left(
  d^2\bar H_1^2/(2k^2)+dc\bar H_1/k^3-c\bar H_2/k^2\right)
       +q_s p K_{4,1}.\nonumber
\end{align}
Functions inside a trace are evaluated at $k$. The two terms with factor $c$ inside the last trace are odd about zero.

\begin{lemma}\label{auxcoeff}
On units there are functions $g_b(k),h_b(k)$, independent of $s$, even about zero, such that
\[
 [Y^0]G_b=d g_b,\qquad [Y]G_b=d^2 h_b+o_b,
\]
where $o_b$ is odd about zero and may depend on $s$. All three functions divided by $p^{e_b}$ are integral restricted series in $k,k^{-1}$ on units. They are extended by zero at nonunits.
\end{lemma}
\begin{proof}
In $P_i(Y,k)$ the coefficients of $Y$ and $Y^2$ are respectively
$d i k^{i-1}$ and $(s+2)\binom i2 k^{i-2}$. Thus in $L_a$ the first coefficient is $d$ times an even series in $k$ and the second is odd. The same description applies to $R_a B_a$, with a further even term proportional to $d^2$ at degree two. Explicitly, if $\ell_{a,j}=[Y^j]L_a$, the quadratic coefficient is
\[
 \ell_{a,2}+\tfrac12 z_a\ell_{a,1}^2+
 \ell_{a,1}\sum_{j<a} z_j\ell_{j,1}.
\]
After division by $Y$ and multiplication by $k^{-2}(1+2Y/k+\cdots)$ the extra term at degree one is odd. In differences for $b\ge1$ the linear and odd quadratic terms carry $p^{e_b}$ by Lemma~\ref{dilation}. For the even quadratic terms involving $z_b,z_{b-1}$ use $3b\ge e_b$. In the common sum with $j<b-1$ factor out $\ell_{b,1}-\ell_{b-1,1}$. The estimates apply after stripping $d$ from each linear coefficient because $i=5$ supplies the same factor five. This includes $d=0$.
\end{proof}

\section{Induction and proof of Theorem A}\label{end}
For $b\ge0$ set
\[
 X_b=[M^{-1}]F_b,\qquad Y_b=[M^0]F_b,\qquad Z_b=[M]F_b .
\]
These are restricted series in $x$, polynomial in $d=s-2$ of degrees at most $0,1,2$ respectively, by \eqref{Ucoeff}, Lemma~\ref{auxcoeff} and the recurrence below. Use $f^+(x)=(f(x)+f(-1-x))/2$ for the even part and $f^-=f-f^+$ for the odd part. Put $\eta_b=\mathbf1_{b=0}$. Comparing coefficients in \eqref{transfer} gives
\begin{align}
 X_{b+1}&=p^{-1}\T X_b-\eta_b X_0,\label{X}\\
 Y_{b+1}&=\T(Y_b+d g_b+dH_1 X_b)-\eta_bY_0,\label{Y}\\
 Z_{b+1}&=p\T\Big(Z_b+d^2 h_b+o_b+dH_1(Y_b+d g_b)\notag\\
 &\hspace{36mm}+(d^2H_1^2/2-cH_2)X_b\Big)-\eta_b Z_0 .\label{Z}
\end{align}
In these formulas $g_b,h_b,o_b$ supported on units are summed by $\T_*$, since their values at nonunits are zero.

\begin{proposition}\label{ind}
For every $b\ge0$, $X_b,Y_b,Z_b$ belong coefficientwise in $d$ to $p^{e_b}\R(x)$. For every fixed $s\ge0$ and also for $s=-1$, the coefficients $[M^j]F_b$ for $j\ge2$ are divisible by $p^{e_b}$ at every nonnegative integer $x$. The Laurent series converges at each nonzero integral $M$.
\end{proposition}
\begin{proof}
First \eqref{X} gives $X_0=P_1^{*}$ and $X_b=P_{b+1}^{*}-P_b^{*}$ for $b\ge1$. These have the required valuation by Lemma~\ref{powers}, and are even. All three initial coefficients are integral by \eqref{Ucoeff}. Higher coefficients of $U$ at degree $j$ are divisible by $p^j$, from the prefactor $1/(pM)$ and the argument $pM$.

\smallskip\noindent\emph{Step 1. Two exact parity identities.}
The contribution to \eqref{Y} from $g_b$ is even after summation, and $H_1X_b$ is even. Thus
\begin{align}
 Y_0^-&=c K_{3,1},&
 Y_b^-&=c(K_{3,b+1}-K_{3,b})\quad(b\ge1).\label{oddY}
\end{align}
The even part is $d$ times a series independent of $d$, first by \eqref{Ucoeff}, then by \eqref{Y}. This bounds $Y_b^-$ independently of the induction.

For the even part of $Z_b$ retain only the constant and linear terms in $d$, that is, work modulo the ideal $(d^2)$ in the polynomial ring. In \eqref{Z}, the trace of $o_b$ is odd. The term $dH_1Y_b^-$ is odd and $dH_1Y_b^+$ has the factor $d^2$. Also $H_2X_b$ is odd. All other new terms contain $d^2$. It follows from \eqref{Ucoeff} and \eqref{Z} that
\begin{align}
 Z_0^+&\equiv q_s p K_{4,1}\pmod{(d^2)},\nonumber\\
 Z_b^+&\equiv q_s(p^{b+1} K_{4,b+1}-p^b K_{4,b})\pmod{(d^2)}
 \qquad(b\ge1).\label{evenZ}
\end{align}
Thus Lemma~\ref{powers} already bounds the constant and linear coefficients in $d$ of the even part at every height.

\smallskip\noindent\emph{Step 2. The possible errors are constant in $x$.}
Assume the bounds through height $b$. In \eqref{Y} the even terms after division by $p^{e_b}$ are traces of even functions of type II, either about $-1/2$ for $\T$ or about zero for $\T_*$. For $Y_b^+/d$ the division by the indeterminate $d$ just extracts a coefficient. Hence the even part from these traces is constant in $x$ modulo $p^{e_b+2}$. For $b=0$ the even part subtracted from $U$ also has this property by \eqref{Ucoeff}. Since $e_{b+1}\le e_b+2$, \eqref{oddY} now gives
\[
 Y_{b+1}\equiv d\,a\pmod {p^{e_{b+1}}}
\]
for a scalar $a\in\Zp$ independent of $x,d$.

For \eqref{Z} divide the argument of the trace by $p^{e_b}$. Every resulting term is of type I by the induction hypothesis, \eqref{localseries} and Lemma~\ref{auxcoeff}. Its trace is constant in $x$ modulo $p$, and the prefactor $p$ supplies one more power. The subtracted $Z_0$ when $b=0$ is constant modulo $p^2$ for the same reason in \eqref{Ucoeff}. Therefore the odd part vanishes modulo $p^{e_{b+1}}$. By \eqref{evenZ} only the quadratic coefficient in $d$ of the even part can remain. Thus
\[
 Z_{b+1}\equiv d^2\,a'\pmod {p^{e_{b+1}}}
\]
for another scalar $a'$ independent of $x,d$.

\smallskip\noindent\emph{Step 3. All higher coefficients.}
For fixed $s$ the coefficient at $M^j$, $j\ge2$, of the trace in \eqref{transfer} is divisible by $p^{e_b+j}$. Indeed the substitution $Y=pM$ supplies $p^j$ even for products involving the simple pole, since the two degrees add to $j$. The remaining coefficients of $D$ are integral and those of $F_b,G_b$ have order at least $e_b$. The possible subtraction of $U$ costs nothing at $j\ge2$ because $e_1\le2$. These estimates also prove convergence.

\smallskip\noindent\emph{Step 4. Determining the two scalars.}
Apply Lemma~\ref{rec} at height $b+1$ with $n=1$. Its first sum vanishes modulo $p^{e_{b+1}}$ by Lemma~\ref{dilation} for $s=0,-1$ since the initial binomials are units. The other sum is just $F_{b+1}(1,0)$, as $W(1,0)=1$. Lemma~\ref{anchors}, the pole bound and Step 3 therefore give
\[
 -2a+4a'\equiv0,\qquad -3a+9a'\equiv0\pmod{p^{e_{b+1}}}.
\]
Subtracting the first row times $3/2$ from the second gives $3a'\equiv0$, then $2a\equiv0$. The determinant is $-6$, a unit at every allowed prime. Both scalars vanish at the required precision. This proves the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
The first sum in \eqref{master} belongs to $p^{e_b}\Zp$ by Lemma~\ref{dilation} and integrality of $T_s(n,k)$ for $s\ge0$. In the second sum $W(n,x)$ is integral. Proposition~\ref{ind} gives the desired order after multiplication by $n^3$, since the only possible negative power of $n$ is $n^{-1}$. This also covers $p\mid n$.
\end{proof}

\section{Code and reproducibility}
Our Zenodo supplement~\cite{Code} (\href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}) contains the code in \texttt{N21/code}.

For $n=1,s=1$ the next digit, obtained by dividing the left side of \eqref{goal} by $p^{5b+3-\delta}$ and reducing modulo $p$, is
\[
\begin{array}{c|rrrr}
p&5&7&11&13\\ \hline
 b=1&0&4&3&5\\
 b=2&0&4&3&5
\end{array}
\]
For instance $A_1(1)=3$, $A_1(7)=1004307$ and $A_1(49)\equiv5357320\pmod{7^9}$. Substitution yields $4\cdot 7^8\bmod 7^9$. At $p=5,n=b=1,s=0$ the next digit is two, so the loss at five cannot be removed uniformly.

Run \texttt{python check.py} with Python 3.9 or later and assertions enabled. To compute the two binomials start at $k=0$ with both equal to one. Multiply at step $k$ by $(N-k+1)/k$ and $(N+k)/k$, respectively. Remove the powers of $p$ before modular inversion and accumulate their valuations separately. For the largest height $b=B$ in a run the modulus is $p^{5B+4-\delta}$. Direct rational summation checks every row with $N<76$.

The tests use every prime from five through $101$, with multipliers $1,2$ and additionally $3,5,7,12$ at primes up to $13$. At multiplier one the largest $b$ is $5,4,3,3,2,2,2$ for $p=5,7,11,13,17,19,23$ respectively and one thereafter. For the other multipliers the cap is two up to $13$ and one thereafter. At each pair take $s=0,1,2,3,4,2p-1,p,p+1,2p+3$ and add $-1$ at multiplier one. The file \texttt{checks.csv} records $920$ tests, of which $790$ have nonzero next digit. An additional program, \texttt{blocks.py}, uses exact rational numbers before reduction. It reconstructs $J_a$ from the original binomial quotients, forms the transfer, and tests \eqref{master} together with $M F_b(M,x)\in p^{e_b}\Zp$ at every initial index $x$ in its range. It uses $p=5,7,11$, $b=1,2$, $n=1,2,3,p$ subject to $np^{b+1}\le750$, and $s=0,1,2,3,5$ with $s=-1$ added at $n=1$. There are $225$ individual blocks and $90$ exact identities. These computations are separate from the proof.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with mathematical development, literature searches, drafting, programming and checks. No formal certification or complete independent human review is claimed.

\end{document}